\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,hyperref}
\hypersetup{hidelinks}
\newcommand{\R}{\mathbb R}
\title{Which polynomial weights have nonnegative mixed coefficients on zonoids?}
\author{requirebuzz}\date{}

\begin{document}\maketitle
\begin{abstract}
We characterize the real polynomial weights whose integrals over every centered zonoid sum give only nonnegative mixed coefficients. In dimension at least three the even part must be a nonnegative constant plus a positive semidefinite quadratic form; in the plane the homogeneous even components are precisely nonnegative combinations of even powers of real linear forms. We also determine exactly which individual monomials in centered segment sums have a fixed sign for radial and directional even-power weights. In dimensions at least three, the first sign-indefinite class has \(n+4\) odd exponents. Up to \(n+2\) odd exponents we give a joint criterion for an arbitrary homogeneous weight, including a convexity characterization for quartics. This sharpens the radial and quadratic classifications in a different direction; those prior cases are not claimed as new.
\end{abstract}

\section{Statements}
A zonoid is a Hausdorff limit of Minkowski sums of segments centered at zero. All integrals use \(n\)-dimensional Lebesgue measure; degenerate sets are allowed. Given a real polynomial \(F\), consider
\(M_F(\lambda)=\int_{\sum_i\lambda_i K_i}F(x)\,dx,\ \lambda_i\ge0\).
The odd part of \(F\) always integrates to zero. The three assertions below concern the even part.
 
\paragraph{A. Sign at a specified exponent.}
Take \(F=|x|^{2q}\) or \(F=(u\cdot x)^{2q}\) for \(u\ne0\), \(q\ge1\), and let each \(K_i\) be an independently variable centered segment. For \(|\alpha|=n+2q\) put \(r=|\{i:\alpha_i\ {\rm odd}\}|\). The coefficient of \(\lambda^\alpha\) is identically zero if \(r<n\). It is universally nonnegative and sometimes positive if \(r\ge n\) and either \(n\le2\) or \(r\le n+2\). If \(n\ge3\) and \(r\ge n+4\) it takes both signs. In the regime \(n\ge3,q\ge2\), \(n+4\) is the exact minimum number of separate segment variables needed for negativity. This is not a bound on the number of variables when a single variable represents a whole zonotope.

\paragraph{B. A weight classification.}
Nonnegativity of all coefficients on zonoids is equivalent to the same property on segments. It holds exactly when the constant term is nonnegative and:
\begin{itemize}
\item for \(n\ge3\), the remaining even part is a positive semidefinite quadratic form;
\item for \(n=2\), each homogeneous part of even degree \(2q>0\) is a finite nonnegative linear combination of \((a\cdot x)^{2q}\);
\item for \(n=1\), every coefficient of even degree is nonnegative.
\end{itemize}
In \(n\ge3,q\ge2\), every nonzero homogeneous weight of degree \(2q\) has both signs at each exponent in the last regime of A.

\paragraph{C. Joint classification at low odd count.}
Let \(F\) be homogeneous of degree \(2q\) and put
\[
    L_F(p)=p(\partial_x)F(x)/(2q)!
\]
for dual homogeneous polynomials \(p(z)\) of degree \(2q\). Universal nonnegativity at every exponent with at most \(n+2\) odd entries is equivalent to that at every exponent with exactly \(n\) odd entries, and to
\[
      L_F\left(\prod_{j=1}^q(w_j\cdot z)^2\right)\ge0
                 \quad(w_1,\dots,w_q\in\R^n). \tag{1}
\]
Testing at exactly \(n\) odd entries needs at most \(\max(n,q)\) separate segment variables. For quartics (\(q=2\)) the condition is convexity. Thus in dimension at least three, between \(n\) and \(n+3\) segment variables the universal coefficientwise-nonnegative quartics are exactly the convex quartics, whereas \(n+4\) variables leave only zero.

\section{Zonotope formula}
For polytopes and positive parameters the normal fan of the Minkowski sum is the common refinement of the fans of the summands. This follows because equality of a support function in a convexity inequality is equivalent to equality of every positively weighted term. The vertices of the sum, and barycenters of its faces for a fixed barycentric subdivision, are linear in the parameters. Integrating over the subdivision by affine simplex substitutions proves polynomiality, homogeneous of degree \(n+2q\) for a homogeneous \(F\) of degree \(2q\). If the sum is lower-dimensional the integral is zero. Hausdorff convergence implies almost-everywhere convergence of the convex-set indicators off the limiting boundary (also for lower-dimensional limits), so the integrals converge in bounded families. Interpolation on a fixed positive grid of size \(n+2q+1\) per variable then gives coefficientwise convergence, extending polynomiality to all convex bodies. For zonotopes assign separate variables to constituent segments and then identify those belonging to the same body; approximation proves the segment-to-zonoid reduction. To polarize a coefficient, replace a variable of exponent \(\alpha_i\) by the sum of \(\alpha_i\) independent copies. The new all-linear coefficient is the old one multiplied by \(\prod_i\alpha_i!\).
 
Write the segment generators as \(v_1,\dots,v_s\) and \(B\) for a basis subset of \(n\) columns, with \(d_B=\det V_B\). Choose generic heights \(h_i\) so each residual \(r_{Bj}=h_j-h_B^tV_B^{-1}v_j\) for \(j\notin B\) is nonzero; put \(\sigma_{Bj}=\operatorname{sgn}(r_{Bj})\). Project the upper facets of the zonotope generated by the lifted vectors \((v_i,h_i)\): the free generators of an upper facet are exactly a basis \(B\), and every other generator is set to \(\sigma_{Bj}\lambda_j v_j\) in the projected cell. Indeed an upper normal is \((-a,1)\), with \(a\cdot v_i=h_i\) on the free basis, and generic heights exclude any other free generator. The top point of each vertical fiber is unique, so the projected tiles have disjoint interiors and fill the zonotope up to their boundaries. Thus the contribution of \(B\) is
\[
 2^n|d_B|\prod_{i\in B}\lambda_i
 \ \mathbb E F\left(\sum_{i\in B}U_i\lambda_i v_i+
                  \sum_{j\notin B}\sigma_{Bj}\lambda_jv_j\right), \tag{2}
\]
where \(U_i\) are independent uniform variables on \([-1,1]\). When only a basis remains this is the direct parallelepiped formula. If the rank is smaller than \(n\), the integral is zero.

Let \(O\) be the odd-exponent set, \(\beta_i=\lfloor\alpha_i/2\rfloor\). In a pure direction \(F(x)=(z\cdot x)^{2q}\), the coefficient is the following polynomial in \(z\):
\[
 \frac{2^n(2q)!}{\prod_i\alpha_i!}
 \prod_i(z\cdot v_i)^{2\beta_i}
 \sum_{B\subseteq O,\ |B|=n}|d_B|
             \prod_{j\in O\setminus B}(\sigma_{Bj}\,z\cdot v_j), \tag{3}
\]
where nonbases are omitted. In (2), an even-exponent basis variable has an odd remaining moment, hence zero. For an odd-exponent basis variable its even uniform moment is \(1/\alpha_i\), converting the corresponding \((\alpha_i-1)!\) into \(\alpha_i!\). This yields (3). Rotation invariance gives the radial moment by a positive constant times averaging the directional one over the sphere.

\section{Positive cases and the seven-segment certificate}
For the sign in a fixed direction one may assume all \(z\cdot v_i=1\) by reversing segment generators and using positive variable scalings; perpendicular cases follow by continuity. The planar positivity for all degrees reduces by polarization to an even number \(s\) of distinct generators \((1,t_i)\) with \(t_1<\dots<t_s\). Take \(h_i=t_i^2\), so \(r_{\{i,j\}k}=(t_k-t_i)(t_k-t_j)\). The sum in (3) for the all-linear exponent becomes
\[
 \sum_{i<j}(-1)^{j-i-1}(t_j-t_i)
       =\sum_{\substack{1\le i<s\\ i\ {\rm odd}}}(t_{i+1}-t_i)\ge0.
\]
For each consecutive gap, factor its coefficient into the two alternating sums of lengths \(i\) and \(s-i\); both are one exactly for odd \(i\). Dimension one is immediate by integrating even powers on intervals.

Here is the quadratic zonoid positivity calculation used in what follows. For \(s=n+2\) all maximal minors can be assumed nonzero, and \(z\cdot v_i=1\). Take a \(2\times s\) matrix with rows spanning \(\ker V\), columns \(c_i=(a_i,b_i)^t\), all \(b_i\ne0\) after changing the row basis. Complementary minors give \(|d_{[s]\setminus\{i,j\}}|=\kappa|\det(c_i,c_j)|\) for some \(\kappa>0\). This is seen in the chart \(V=[I,D]\) by taking kernel matrix \([-D^t,I]\); the minors reduce to exactly the same minors of \(D\). Choose heights with \(Ch=(1,0)^t\); for the complement \(\{i,j\}\) the residuals solve \(c_i r_{Bi}+c_j r_{Bj}=(1,0)^t\), so their product sign is \(-\operatorname{sgn}(b_i b_j)\). Since \(\sum b_i=0\), sorting \(s_i=a_i/b_i\) gives the sum in (3) as \(\kappa\) times
\[
 -\sum_{i<j}b_i b_j|s_i-s_j|
      =\sum_k(s_{k+1}-s_k)(b_1+\cdots+b_k)^2\ge0 .
\]
Applying the same claim to any positive semidefinite quadratic form reduces to directional squares. This is the known quadratic regime, included to establish its use in (3).

An explicit certificate in dimension three uses \(v_i=(1,x_i,y_i)^t\) with
\[
 (x_i,y_i)=(0,0),(0,1),(1,0),(1,1),(1,3),(2,2),(3,1),\qquad h_i=100^{i-1}.
\]
For each basis and omitted \(j\), compute \(d_B r_{Bj}\) as the determinant of the lifted \(4\times4\) matrix with columns \(B,j\). Expansion along its bottom row has a unique dominant nonzero power of \(100\), since every \(3\)-minor has modulus at most \(18\). In lexicographic order the exact values of \(D_B=|d_B|\prod_{j\notin B}\sigma_{Bj}\), zero for a nonbasis, are
\[
 \begin{pmatrix}
 1&-1&1&-2&3\\ -1&3&-2&1&-2\\ 0&-2&4&-8&4\\
 1&-3&3&-3&2\\ -1&0&-3&6&-3\\ 0&1&-2&-3&6\\ 3&2&-4&-2&0
 \end{pmatrix}.
\]
Their sum is \(-1\), their absolute sum \(83\); these are also reproduced by the accompanying integer arithmetic. Thus for \(q\ge2\), \(F=x_1^{2q}\), \(\alpha=(2q-3,1,1,1,1,1,1)\), formula (3) gives \(-8(2q)!/(2q-3)!\). One fixed rational perturbation yields radial negativity at all these degrees: send each generator to \(v_i'=(1,\epsilon x_i,\epsilon y_i)\), \(\epsilon=1/100\). The determinant magnitudes acquire factor \(\epsilon^2\); residual signs are unchanged. The multilinear form associated to \(|x|^{2q}\) averages over all pairings the products of the paired inner products, by checking on the diagonal. In each coefficient contribution at most four arguments differ from \(e_1\), so at most two inner products differ from one, each lying in \([1,1+18\epsilon^2]\). Hence the signed sum is at most
\(-1+83((1+18\epsilon^2)^2-1)<0\), times a positive factor. Appending a single independent axis segment in every additional dimension, with exponent one there, multiplies the old coefficient by \(2^{n-3}\): any positive-degree use of the new coordinates in the weight gives larger exponent there. For a fixed degree and dimension the negative coefficients persist under approximating each segment by a thin full-dimensional centered ellipsoid, which is a zonoid since a Euclidean ball is given by an average of centered segments, and this property is stable under linear maps.

\section{Sharp parity and the full weight cone}
If \(r<n\), (3) is empty. When \(r=n\), its sum is a single nonnegative determinant. When \(r=n+2\), the sum is the degree-two directional coefficient for just those odd-labeled segments, divided by a positive constant: it is nonnegative as a quadratic form in \(z\) by the preceding calculation. No parity between these cases can occur since \(r\equiv n\pmod2\). For \(n\le2\) use the already-established positivity and averaging. To realize a positive coefficient when \(r\ge n\), assign \(n-1\) odd labels to separate orthogonal axes and all other generators to the remaining axis. Each group has odd total exponent, and direct integration of the direction weight, with its direction nonorthogonal to every axis, has a positive corresponding box coefficient. The radial box coefficient is positive as well.

For \(n\ge3,\ r\ge n+4\) first use only the odd labels. Start with the certificate for \(n+4\) segments at total degree \(r\) and moment degree \(r-n\). Give \(n+3\) odd labels the distinct generators other than the first one, and give the remaining \(r-(n+3)\) labels copies of the first segment. The all-linear coefficient is a positive factorial times the certificate coefficient, by polarization. In higher dimensions use the added axes; if needed perturb the generators slightly so all directional projections are nonzero, retaining the strict negative sign. Normalize them then to projection one, and add the even labels with any such generators. Formula (3) shows that replacing the exponent-one odd labels by any prescribed odd exponents, and inserting even exponents on other labels, does not change the sign: in the normalized direction only the odd set determines the determinant sum. For radial signs, after rotating the direction to the first axis, apply \(\operatorname{diag}(1,\delta,\ldots,\delta)\) to all generators. The radial coefficient divided by the volume factor tends to the directional coefficient as \(\delta\downarrow0\), hence can be negative. This proves A.

Only one homogeneous degree of \(F\) contributes at each total mixed degree, so no cancellation between different homogeneous degrees affects universal positivity. For homogeneous \(F\) of degree \(2q\), and any \(a\ne0\), choose an invertible \(A_0\) with first column \(a\). Under the simultaneous linear transformation \(A_0\operatorname{diag}(1,\delta,\ldots,\delta)\) of all generators, dividing the integral by the volume factor leaves the transformed weight converging to \(F(a)x_1^{2q}\). Coefficients depend linearly and continuously on the weight. A positive directional coefficient from A forces \(F(a)\ge0\) under universal positivity. For \(n\ge3,q\ge2\), the negative example forces \(F(a)\le0\), so \(F=0\). This also proves the both-signs assertion for every nonzero such \(F\) at each sign-indefinite exponent. For \(q=1\) nonnegativity means the form is positive semidefinite, and its sufficiency was proved above. Constants reduce to volume, and dimension one to interval integration.

For the planar converse, \(L_F(p)\) is a nondegenerate differential pairing and \(L_{(a\cdot x)^{2q}}(p)=p(a)\); the pure powers span by this identity. Test with two basis generators and \(q\) additional segments \(w_j\) at exponent list \((1,1,2,\dots,2)\). Formula (3) gives a positive factor times \(L_F(\prod_j(w_j\cdot z)^2)\). Every nonnegative real binary form is a nonnegative sum of such products: its real linear factors have even multiplicity and each conjugate pair can be written as a sum of two real squares, after choosing the positive overall normalization. Expand the product. Thus \(L_F\) is nonnegative on all nonnegative binary forms. The cone generated by \((a\cdot x)^{2q}\) is closed, since unit \(a\) give a compact family normalized to pairing one with \(|z|^{2q}\). Its dual is precisely the cone of forms nonnegative on real directions. Finite-dimensional separation proves that \(F\) belongs to the generating cone. The reverse follows from planar directional positivity. This completes B.

\section{Restricted positivity and separation of cones}
Testing (3) with \(n\) odd basis labels and adding an exponent two for each chosen \(w_j\) tests (1). For generic directions, when \(q\le n\) extend them to a basis, and when \(q>n\) choose a basis among them; by continuity this works for every \(q\)-tuple using at most \(\max(n,q)\) labels. Conversely in (3) the remaining sum at \(r=n\) is a nonnegative constant, and at \(r=n+2\) a positive semidefinite quadratic form in \(z\), by the known quadratic calculation. Decompose the latter into squares of linear forms. Thus applying \(L_F\) to (3) gives a nonnegative number whenever (1) holds, proving C. At \(q=2\) the left-hand side of (1) is \(D^2F(w_1)[w_2,w_2]/12\), so it is nonnegative in every pair exactly when \(F\) is convex. The sharp first bad segment count in A and the compression argument in B prove the quartic statement. 

The cone in (1) strictly contains the pure-power cone for \(n\ge3,q\ge2\). Indeed the cone generated by products \(\prod_j(w_j\cdot z)^2\) is closed: unit-vector choices are compact, and spherical integration gives a uniformly positive normalization. The nonnegative form \((z_3^2-z_1^2-z_2^2)^2 z_3^{2q-4}\) is not in this cone. Restrict to the first three coordinates and discard identically zero terms; each remaining nonnegative product would have to vanish on every point of \((\cos t,\sin t,1)\), but a nonzero linear form has at most two zeros on that circle. Separate by a linear functional \(L_F\). This gives a weight satisfying (1) but not in the pure-power cone. For instance the quartic
\[
 F(x,y,z)=(x^2+y^2)^2+6(x^2+y^2)z^2+z^4
\]
is convex: write it as \(((r+z)^4+(r-z)^4)/2\) with \(r=(x^2+y^2)^{1/2}\) and use convexity and monotonicity in \(r\ge0\). Yet \(L_F((z^2-x^2-y^2)^2)=-1/3\), so it is not a nonnegative sum of fourth powers.

\section{Attribution and limits}
Alesker's \href{https://arxiv.org/pdf/math/9905204}{Question 4 (1999)} asks about radial moments. Mao and Liu, \href{https://arxiv.org/abs/2612.19832v1}{arXiv:2612.19832v1}, establish the positive semidefinite quadratic zonoid case. The public \href{https://github.com/73is37backwards/loose-ends/pull/164}{loose-ends PR 164} already states the radial classification \(n\le2\) or \(q=1\), and a quadratic dimension-four counterexample beyond zonoids. Those are not priority claims here. We include radial/directional examples and the known positivity for the proofs of the coefficient-specific parity, arbitrary weight and restricted-cone classifications. In particular this note does not resolve the three-dimensional quadratic question for arbitrary centrally symmetric convex bodies.

\noindent AI assistance was used.
\end{document}